\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Integer reweighting beyond the square root},
 pdfsubject={Sieve methods and combinatorial number theory},
 pdfauthor={Changlong Du, Zixi Li, Yu Peng},
 pdfkeywords={parity problem, sieve methods, integer reweighting, level of distribution, reflected primes, rational certificates}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\title[Integer reweighting beyond the square root]{Integer reweighting beyond the square root}
\author{Changlong Du}
\author{Zixi Li}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\ifXeTeX\renewcommand{\setminus}{\mathbin{\backslash}}\fi
\begin{abstract}
For an even integer $N$, list the coprime central integers $x$ for which
$N-x$ is prime. How much prime mass can one recover from the number of
listed integers divisible by each $d\le N^{0.507}$? We develop the argument
in the S31 records that, outside an exceptional set of arbitrary logarithmic
saving, weights in $\{0,1,2\}$ preserve every one of these counts while
assigning zero weight to all prime $x$. The construction uses triples,
quadruples and a disjoint family of rows with a large prime cofactor.
We isolate the analytic estimate, the rational certificate on $2614$ cells
and the integer repair. Two finite examples illustrate the quantifiers.
The resulting obstruction concerns inferences about bounded weights
from the specified observations.
\end{abstract}
\maketitle
\markboth{C. Du, Z. Li, and Y. Peng}{Integer reweighting beyond the square root}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\newcommand{\Rws}{\mathcal R_N}
\newcommand{\Sng}{\mathfrak S}
\newcommand{\PPp}{\mathbb P}
\newcommand{\Expct}{\mathbb E}
\newcommand{\pind}{\mathbf 1}

\section{The observation problem}

Write $L=\log N$, $I=(N/3,2N/3)$ and
\[
 \Rws=\{x\in I\cap\mathbb Z:(x,N)=1,\ N-x\in\PPp\},\qquad
 D=\lfloor N^{507/1000}\rfloor ,
\]
where $\PPp$ denotes the primes. Define the singular series and scale by
\[
 \Sng(n)=2\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
            \prod_{\substack{\ell\mid n\\\ell>2}}\frac{\ell-1}{\ell-2},
 \qquad A=\frac{\Sng(N)|I|}{L^2}.
\]
Both products run over primes. Let $G=\#(\Rws\cap\PPp)$ count ordered
prime rows. Write
\[
 D_d(w)=\sum_{\substack{x\in\Rws\\d\mid x}}(w(x)-1),
 \qquad P(w)=\sum_{x\in\Rws\cap\PPp}w(x).
\]
All asymptotics below are for even $N\in[X,2X]$. A property holds
\emph{typically} if for every fixed $J>0$ it holds outside
$O_J(X/(\log X)^J)$ even integers for sufficiently large $X$. The
exceptional set may depend on $J$.

\begin{theorem}[Target statement of the S31 extension]\label{thm:main}
Typically $G=(1+o(1))A$, and there exists a single function
$w:\Rws\to\{0,1,2\}$ with
\begin{equation}\label{eq:erase}
 P(w)=0,\qquad D_d(w)=0\quad(1\le d\le D).
\end{equation}
For each such $d$, the summand in $D_d$ may also be multiplied by any
real-valued function of the joint vector
$(v_\ell(x),v_\ell(N-x))_{\ell\le N^{0.007}}$ over primes $\ell$.
\end{theorem}

Thus two tables on exactly the same arithmetic rows give the same
counts and different prime masses. The unit table still has $G$ prime
rows. The modified table can use a composite row twice. Requiring binary
weights would give only the unit table by the equation at $d=1$.
Products of divisibility indicators are covered when their least common
multiple is at most $D$. No complete family of residue histograms or
subinterval counts is imposed.

We reorganize \cite{switch31} with the estimate from \cite{dilate44}
recorded separately. Earlier constructions in \cite{tail31} preserved
an exact small-prime histogram or approximately preserved much deeper
divisor data. The distinction between a zero error for each $d$ and a
small sum of absolute errors is central here.

\section{The discrete switching lemma}\label{sec:switch}

Put $K=128$, $\delta=1/K$, $\beta=63/K$. Write $t_a=\log a/\log x$
for each prime factor of a squarefree $x$. Select two families of rows.
\begin{itemize}
 \item A triple $x\in T$ has three coordinates in $[\delta,\beta]$.
 \item A quadruple $x=abcs\in Q$ has four coordinates in the same
 interval, with $s$ the largest prime. Every pair among $a,b,c$
 has coordinate sum at most $\beta$. Also
 $t_s-\max(t_a,t_b,t_c)\ge 4/K$.
\end{itemize}
Every pair on a triple exceeds $D$, as does every pair containing $s$
on a quadruple. Their coordinate sums are at least
$1-\beta=0.5078125$, and $(N/3)^{1-\beta}>D$ eventually. All triple
products on quadruples exceed $D$ as well.

For $m=a$ or $m=ab$ used below let
\[
 \mathcal B_m=\{x=mr\in\Rws:r>D,\ r\in\PPp\},\qquad
 B_m=\#\mathcal B_m.
\]
Here $m\le N^\beta$, so prime $r=x/m$ automatically exceeds $D$ for
large $N$. The pools are pairwise disjoint since $D^2>N$.
They avoid $T,Q$ and the prime rows. The visible divisors of $mr$
are exactly the divisors of $m$.

Let $T_a$ count incidences in triples. Let $S_a,R_a$ count the small and
largest roles in quadruples respectively, and $P_{ab}$ count occurrences
of the unordered small pair $\{a,b\}$. Put $U_a=T_a+S_a-R_a$.

\begin{lemma}\label{lem:switch}
If $|T|=G/2$ and the counts satisfy
\[
  P_{ab}\le B_{ab},\qquad R_a\le B_a,\qquad U_a\le B_a ,
\]
then \eqref{eq:erase} holds for a table with the stated joint-vector
property.
\end{lemma}
\begin{proof}
Start with unit weights. Subtract one on $T$, add one on $Q$, then
subtract one on $P_{ab}$ distinct rows of each $\mathcal B_{ab}$.
This cancels each pair column. Each small vertex of a quadruple gains
one unit there and loses two units in pair pools. The resulting
single-prime error at $a$ is $-U_a$. Since $U_a\ge -R_a$, we can
compensate it in $\mathcal B_a$ by changing $|U_a|$ distinct weights,
each by $\operatorname{sgn}U_a$. The total increment before changing
prime rows is
\[
 -|T|+|Q|-3|Q|+\sum_a U_a
 =-|T|-2|Q|+3|T|+2|Q|=2|T|.
\]
The involution $x\mapsto N-x$ on prime rows has no fixed point by
coprimality, so $G$ is even. Subtracting one on all prime rows balances
$d=1$ and leaves every other observed count unchanged. On every changed
row the two small-prime valuation vectors vanish, since
$(N/3)^{1/K}>N^{0.007}$ eventually.
\end{proof}

\section{A rational allocation with simultaneous slack}\label{sec:grid}

Index the cells by nondecreasing tuples $\mathbf i=(i_1,\ldots,i_k)$ of
length $k=3,4$ with entries from $2$ through $62$ summing to $K$. For
$k=4$ impose $i_2+i_3\le61$ and $i_3<i_4$. These imply $i_4-i_3\ge6$.
For multiplicities $m_j=\#\{h:i_h=j\}$ define
\[
 F(\mathbf i)=\frac{K}{\prod_h(i_h+1)\prod_jm_j!},\qquad
 V_i=\frac{K}{(i+1)(K-i+1)},
\]
\[
 E_{ij}=\frac{K}{(1+\pind_{i=j})(i+1)(j+1)(K-i-j+2)}
 \quad (i\le j).
\]
Assign each cell mass $z_{\mathbf i}$. Define $T_i,S_i,R_i,U_i,P_{ij}$ by
the same incidence rules as in Section~\ref{sec:switch}, using positions
in tuples and summing masses. Repeated bin indices count with multiplicity.

\begin{lemma}[Finite certificate]\label{lem:cert}
There are masses $0\le z_{\mathbf i}\le0.99 F(\mathbf i)$ with triple
mass exceeding $0.505$ and with
\[
 \max_i U_i/V_i<0.990005,\qquad
 \max_i R_i/V_i<0.990004,\qquad
 \max_{i\le j}P_{ij}/E_{ij}<0.990011 .
\]
\end{lemma}
\begin{proof}[Certificate procedure]
Merge the $310$ triples and $2304$ quadruples in lexicographic order.
In \texttt{checks/data.json} concatenate the labels. A dot has value
$n=0$, an \texttt{x} has $n=10000$, and a plus takes the next of $146$
positive integers in the partial list. Use $z_{\mathbf i}=99nF(\mathbf i)/10^6$.
The independent checker \texttt{checks/verify.py} compares fractions
exactly. The following values are rounded down to $12$ places.
\[
\begin{array}{lrr}
 \toprule
 \text{Statistic} & \text{Location} & \text{Floor to 12 places}\\
 \midrule
 \text{Triple mass} & 282\ \text{positive} & 0.505856504557\\
 \text{Quadruple mass} & 1765\ \text{positive} & 0.291532263827\\
 \max U_i/V_i & 39 & 0.990004401498\\
 \max R_i/V_i & 62 & 0.990003036824\\
 \max P_{ij}/E_{ij} & (15,45) & 0.990010385846\\
 \bottomrule
\end{array}
\]
Writing $Z_k$ for total mass on tuples of length $k$, additional checks
give $\sum U_i=3Z_3+2Z_4$, $\sum R_i=Z_4$ and $\sum P_{ij}=3Z_4$.
\end{proof}

\section{From cells to densities}\label{sec:density}

All simplex integrals use the first $k-1$ coordinates as Lebesgue
coordinates. Permute each centre uniformly. Add an independently
permuted vector of cyclic differences $Z'_h=Y_h-Y_{h-1}$ of independent
uniform $[0,1]$ variables with $Y_0=Y_k$. Divide by $K$ to obtain
$t_h=(i_h+Z'_h)/K$. The sum remains one and the support lies in the
ranges of Section~\ref{sec:switch}. The gap loses at most $2/K$.

Before permutation the density on the zero-sum hyperplane is
\[
 \left(1-\max_{0\le j<k}s_j+\min_{0\le j<k}s_j\right)_+,
 \quad s_0=0,\quad s_j=\sum_{h=1}^j Z'_h .
\]
Indeed, the admissible starting values have this length and the linear
change of coordinates has determinant of absolute value one. The
symmetrized density $H_k$ has periodization one on the zero-sum integer
lattice. To see this, delete one edge from the cycle. The remaining
differences are uniformly distributed modulo one by consecutive
translations along the resulting path. Continuity upgrades the density
identity from almost everywhere to everywhere. The same argument applies
to lower-dimensional marginals. Both families have the single-coordinate
density $B(z)=(1-|z|)_+$. The pair density for distinct positions of a
quadruple is denoted by $H_{4,2}$.

Let $f_k$ be the resulting symmetric density of mass $Z_k$ and
$\rho=199/200$. The mass of each distinct ordered centre is
$z_{\mathbf i}\prod_jm_j!/k!$. Using the Jacobian $K^{k-1}$, the pointwise
bound $t_h\le(i_h+1)/K$ on each translated support, and periodization,
we get
\begin{equation}\label{eq:g}
 0\le g_k(\mathbf t)=k!\prod_h t_h\, f_k(\mathbf t)\le\rho .
\end{equation}
Let $u$ be the signed one-coordinate density for $T+S-R$, and $r$
the density of the largest role alone. Put half the mass of each small
pair on either ordering, giving a symmetric density $h$. Then
\begin{align}
 u(v)&\le\frac{\rho}{v(1-v)},&
 0\le r(v)&\le\frac{\rho}{v(1-v)},\label{eq:marg1}\\
 0\le h(v,w)&\le\frac{\rho}{2vw(1-v-w)}.\label{eq:marg2}
\end{align}
Indeed, $u(v)=K\sum_i U_i B(Kv-i)$, so the subtraction is carried out
before bounding. The same identity holds with $R_i$ for $r$.
An ordered pair has mass $P_{ij}(1+\pind_{i=j})/2$ at its centre,
with kernel $K^2 H_{4,2}(Kv-i,Kw-j)$. Use
$1-v-w\le(K-i-j+2)/K$ and periodization once more. Unused centres
carry mass zero.

\section{The analytic input}\label{sec:analytic}

\begin{proposition}[Dilated convolution, central-window form]\label{prop:prime}
Let $\ell=\log X$ and $D_*=X\exp(-\sqrt\ell)$. For every fixed $H>0$,
typically
\begin{equation}\label{eq:conv}
 \sum_{\substack{m\le D_*\\(m,N)=1}}
 \left| \sum_{\substack{p+mr=N,\ mr\in I\\p,r\in\PPp}}
   \log p\log r-\frac{\Sng(Nm)}m |I|\right|
 \ll_{H,J} X/\ell^H .
\end{equation}
\end{proposition}

We detail the proof strategy of \cite[Sections 2--4]{dilate44}, which
gives a stronger variable-window form. The two classical inputs to check
against the original statements are the inverse estimate for large prime
exponential sums and the major-arc approximation
\cite[Propositions 18 and 24]{Tao254}. The endpoint uniformity matters
because $m$ approaches $X$.

\begin{proof}[Analytic proof outline]
Fix an interval $V\subset[0,2X]$, put $e(t)=\exp(2\pi it)$ and use
\[
 F_m(\alpha)=\sum_{mr\in V}(\log r)e(mr\alpha),\qquad
 G_0(\alpha)=\sum_{p\le2X}(\log p)e(p\alpha),
\]
with both sums over primes. On arcs of radius $Q_0/X$ around reduced
fractions of denominator at most $Q_0=\ell^B$, use the major-arc
formula. Elsewhere the crucial estimate, for sufficiently large $B$
depending on $C$, is
\begin{equation}\label{eq:minor}
 \sup_{\alpha\ {\rm minor}}
 \sum_{\substack{M\le m<2M\\m\le D_*}}m|F_m(\alpha)|^2
 \ll_C X^2\ell^{-C}.
\end{equation}
Choose $C_1>C+3$. If at least $M/\ell^{C_1}$ of the sums exceed
$X/(M\ell^{C_1})$ in magnitude, the inverse estimate gives
$q_m\le\ell^R$ with $\|q_m m\alpha\|\le\epsilon=\ell^R M/X$.
The scale $X/m\ge\exp(\sqrt\ell)$ absorbs prime-power errors.
Pigeonholing gives one $q_*$ with at least $M/\ell^P$ hits,
$P=C_1+R+2$. For $M\le\ell^{P+1}$ a single hit puts $\alpha$
on a major arc. Otherwise two successive hits differ by
$h\le 2\ell^P$ for large $\ell$, and
$\eta=\|hq_*\alpha\|\le2\epsilon$. Zero distance settles the claim.
For $\eta>0$, count the hits again within each residue class modulo
$h$, where the lifted progressions have step $\pm\eta$. This gives
\[
 M/\ell^P\ll(M\eta+h)(1+\epsilon/\eta)
 \ll M\epsilon+h\epsilon/\eta .
\]
Consequently $\eta\ll\ell^{2P+R}/X$, again contradicting the minor-arc
choice. The trivial bound $|F_m|\ll X/M$ now proves \eqref{eq:minor}.

Bessel's inequality and $\int_0^1|G_0|^2\ll X\ell$ bound the sum over
$N$ and a dyadic block of $m$ of the squared minor-arc coefficients
weighted by $m$ by $O(X^3\ell^{1-C})$. Summing the blocks and applying
Cauchy--Schwarz with reciprocal weights gives a total absolute error
$O(X^2\ell^{-A_0})$ for any fixed $A_0$, by increasing $C$.

On a major arc $a/q+v$, write $q'=q/(q,m)$. The main terms for $G_0$
and $F_m$ are respectively
\[
 \frac{\mu(q)}{\varphi(q)}\int_0^{2X}e(vt)\,dt,\qquad
 \frac{\mu(q')}{m\varphi(q')}\int_V e(vt)\,dt .
\]
For the second approximation, $\log(2X/m)\ge\sqrt\ell$ and
$(2X/m)q'|mv|\le2Q_0^2$ allow the required logarithmic saving.
Extending the integral gives $|V\cap[0,N]|$. The local series is
\[
 \sum_{q\ge1}\frac{\mu(q)\mu(q')c_q(N)}
                   {\varphi(q)\varphi(q')}=\Sng(Nm)
 \quad ((m,N)=1),
\]
where $c_q$ is the Ramanujan sum. At each prime $l$ dividing $m$, the
reduced denominator drops $l$ and its local factor is $1+1/(l-1)$.
For squarefree $q$ the bounds
\[
 \sum_{m\le D_*}\frac{\varphi((m,q))}{m}\ll\ell\tau(q),\qquad
 \sum_{N\le2X}|c_q(N)|\le2X\tau(q)
\]
give total extension and truncation cost $O(X^2\ell Q_0^{-1/2})$
using $\sum_{q>Q_0}\tau(q)^2/\varphi(q)^2\ll Q_0^{-1/2}$.

Finally subdivide $[0,2X]$ into $\lceil\ell^{P_0}\rceil$ intervals.
The two endpoint errors summed over $m$ cost
$O(X\ell^{3-P_0}+D_*\ell^2)$ per centre by counting multiples.
Take $P_0>H+5$, then $A_0>H+J+P_0+5$ for the grid prefixes.
Markov's inequality removes the stated exceptional set, allowing
$V=I$ to depend on $N$.
\end{proof}

\section{Transfer and the integer repair}\label{sec:transfer}

Equation \eqref{eq:conv} at $m=1$ yields $G\sim A$ after discarding
at most one diagonal. Put $v_m=\log m/L$.
For the allowed pool indices $m=a$ or $ab$ with distinct primes
at least $N^{0.007}$ coprime to $N$ and $m\le N^\beta$, we have
\begin{equation}\label{eq:pools}
 B_m=\frac{A}{m(1-v_m)}+e_m,\qquad \sum_m|e_m|=o(A).
\end{equation}
Here $\log p\log r=L^2(1-v_m+O(1/L))$,
$\Sng(Nm)/\Sng(N)=1+o(1)$ uniformly and $\sum_m1/m=O(1)$ by the
prime reciprocal sum estimate.

Independently sample each squarefree row of rank $k=3,4$ with
probability \eqref{eq:g}. A mark is a prescribed prime occupying a
prescribed role. For $j=0,1,2$ ordered marks with product $m_0$, use
$g$ for $g_k$ times the role indicators, with two marks only for
small pairs of quadruples. The expected count is
\begin{equation}\label{eq:marked}
 \frac{A}{m_0(k-j)!}
 \int \frac{g(v_{a_1},\ldots,v_{a_j},t_{j+1},\ldots,t_k)}
            {\prod_{i>j} t_i}
       \,dt_{j+1}\cdots dt_{k-1}+e(\mathbf a),
\end{equation}
where the free coordinates sum to $1-\sum_{i\le j}v_{a_i}$ and
$\sum_{\mathbf a}|e(\mathbf a)|=o(A)$.

To verify this, label the unmarked primes in all $(k-j)!$ orders.
Take $m$ to be the product of the first $k-1$ primes, leaving the
last prime $r$ to \eqref{eq:conv}. Replacing $\log x$ by $L$ in
the coordinates costs $O(1/L)$ per coordinate. On the enlarged
support each coordinate is at least $\delta/2$, so
$m\le N^{1-\delta/2}\le D_*$ for large $X$. Each $m$ gives at most
$k!$ orderings even when summing over marks. Repeated large prime
factors cost $O_k(\sum_{q\ge N^{0.003}} N/q^2)=o(A)$.
The remaining prime reciprocal measures converge weakly to $dt/t$.
The gap at the largest position makes the role-restricted integrands
continuous after extension by zero. Compactness and a finite net give
uniformity in the marked parameters. Summing uses
$\sum_{\mathbf a}1/m_0=O(1)$. This proves the required total absolute
error without assuming relative accuracy at each mark.

Write $\simeq$ for equality up to errors with total absolute sum $o(A)$.
Equation \eqref{eq:marked} gives
\begin{align*}
 \Expct |T|&=(Z_3+o(1))A,\qquad \Expct |Q|=(Z_4+o(1))A,\\
 \Expct U_a&\simeq (A/a)v_a u(v_a),\qquad
 \Expct R_a\simeq (A/a)v_a r(v_a),\\
 \Expct P_{ab}&\simeq 2(A/(ab))v_av_b h(v_a,v_b)\qquad(a<b).
\end{align*}
The factor two reverses the equal split between pair orderings.
By \eqref{eq:marg1}, \eqref{eq:marg2} and \eqref{eq:pools} the sum
of the positive excesses of the expectations over capacities is $o(A)$.

\begin{lemma}[Removing excess]\label{lem:repair}
For a typical centre, the choices can be made to satisfy all hypotheses
of Lemma~\ref{lem:switch} simultaneously.
\end{lemma}
\begin{proof}
The sum of the variances of the totals and all incidence counts is
$O(A)$, since a row affects a bounded number of counts and independent
row choices have variance bounded by their means. There are $O(N^\beta)$
indices by unique factorization of the pair products. Thus the expected
sum of absolute deviations is $O(\sqrt{N^\beta A})=o(A)$. Some choice
has $|T|=(Z_3+o(1))A$ and total excess $o(A)$.

Remove quadruples until no pair and no largest-role count exceeds its
pool. These counts only decrease. Each deletion can increase positive
$U$-excess by at most one, at the largest vertex. Next process the
primes in increasing order. When $U_a>B_a$, delete a triple containing
$a$ or a quadruple with $a$ small. Some such row exists. Deleting a
triple never increases an excess. Deleting a quadruple can pass a unit
only to a larger prime $s$ with $\log(s/a)/L\ge2/K$. Each initial unit
therefore propagates at most $K$ times, and $o(A)$ deletions suffice.
The lower bound $U_a\ge -R_a\ge-B_a$ persists. Since $Z_3>0.505$
and $G\sim A$, remove surplus triples until $|T|=G/2$. This can only
improve the upper bounds.
\end{proof}

Lemma~\ref{lem:switch} now gives Theorem~\ref{thm:main}, subject to the
analytic input detailed in Section~\ref{sec:analytic}.

\section{What happens to the signed tail?}\label{sec:tail}

For composite $x$ put
\[
 W(x)=\frac1L\sum_{\substack{d\mid x\\d>\sqrt x}}\mu(d)\log(d/\sqrt x).
\]
Set $W(x)=0$ on primes. Let $C(w)=A^{-1}\sum_{x\in\Rws}w(x)W(x)$
and restrict to $\Omega(x)\in\{2,4,6\}$ for $C_{246}(w)$, counting
factors with multiplicity.

\begin{proposition}\label{prop:tail}
For the construction above, the two increments are equal, with
\[
 C(w)-C(1)=C_{246}(w)-C_{246}(1)
   =\frac1A\sum_{x\in T}\frac{\log x}{L}=\frac12+o(1).
\]
\end{proposition}
\begin{proof}
For squarefree composites the kernel is the alternating subset sum of
the positive parts of $(\sum_{a\in S}\log a-\frac12\log x)/L$. On
odd ranks it vanishes by complementary pairing and cancellation of the
linear terms. A pool row $ar$ contributes $\log a/L$. In a quadruple
the active pairs are $sa,sb,sc$, giving $W(x)=(2\log s-\log x)/L$.
The changes in the single-prime pools caused by this quadruple contribute
$(\log(abc)-\log s)/L$, cancelling it. Pair-pool rows are triples.
Each selected triple leaves exactly its three single-prime contributions,
with sum $\log x/L$.
\end{proof}

Absolute levels require an extra input. With the unweighted baseline
of \cite[Section 3]{tail31}, which uses the small-factor estimate of
\cite{tailH}, one obtains $C(w)=1+o(1)$ and
$C_{246}(w)=1.0063069284\ldots+o(1)$. In that argument the even-rank
terms are
\[
 J_{2m}=\frac{(-1)^{m+1}2^{2m-1}}{\pi(2m)!}
             \int_0^\infty\frac{(\arctan u)^{2m}}{u^2}\,du .
\]
They sum to $1/2$ by the cosine series. The terms $J_2+J_4+J_6$ give
the second baseline. An absolute bound for small prime factors is needed
before passing from fixed ranks to the full tail. It plays no role in
the discrete switching lemma.

\section{Two finite tests and a deeper comparison}

For the specific supplied weights, direct enumeration gives the
following. The final column is the first nonzero $D_d(w)$.
\[
 \begin{array}{rrrrrr}
 \toprule
 N&\#\Rws&G&P(w)&D&\text{First error}\\
 \midrule
 848&43&6&0&30&33\\
 16564&607&74&0&137&139\\
 \bottomrule
 \end{array}
\]
At $N=16564$ the separate certificate \cite{finite31} gives a weight
vector with zero prime mass through $186$. For a matching obstruction
write $e_d(x)=\pind_{d\mid x}$ and take $z$ to be the linear combination
of $e_d$ for $d\le183$ specified by the two lists
\texttt{pos2}, \texttt{neg2} in the checker. Their coefficients are
$+1$ and $-1$ respectively. Enumeration gives
$\sum_{x\in\Rws}|\pind_{x\in\PPp}-z(x)-2e_{187}(x)|=72$.
If $D_d(w)=0$ through $186$ and $0\le w\le2$, then
\[
 P(w)-74-2D_{187}(w)\ge-72.
\]
So $187$ is the first prefix forcing positive prime mass, and a witness
with mass two attains the bound there. This is a finite threshold.

The deeper exponent $0.634$ in \cite[Section 3]{smallwindow} comes from
a different problem. Set $b=0.366$ and allow only triples of distinct
primes at most $N^b/4$, their single-prime pools and the prime rows.
With exactly preserved counts through $N^{1-b}$ the available triple
mass has scale
\[
 I_b=\int_{\substack{t_1+t_2+t_3=1\\0<t_i\le b}}
       \frac{dt_1dt_2}{6t_1t_2t_3}.
\]
For changes $z_x$ on triples the prime-mass change is $2\sum z_x$.
Here $I_b\le5/48$, too small to erase $G\sim A$ in this restricted
family. The response $2I_b+o(1)$ of a separate normalized price is a
local capacity result. It does not extend \eqref{eq:erase} to $0.634$.

\section{Limitations and open problems}
The reweighting construction acts on artificial $\{0,1,2\}$-weights
and leaves the unweighted reflected-prime table unchanged; it does
not alter the existence or density of prime pairs at any even centre.
The exceptional set of centres admits arbitrary logarithmic saving
but is not eliminated pointwise, and the depth $N^{0.507}$ reflects
the finite $2{,}614$-cell rational certificate rather than a proved
sharp barrier.

Whether exact zero-error preservation of every divisor count up to
$N^{\theta}$ with $\{0,1,2\}$-weights and zero prime mass extends
uniformly to larger exponents $\theta$, or persists for every
sufficiently large even centre without an exceptional set, remains
open.

\section*{Formal verification}
\begingroup\sloppy
The main theorems, finite certificates, and auxiliary bounds of this
article have been formalized in Lean~4.36.0 (commit
\texttt{611c117bfaf7}, Mathlib
\texttt{fc4f59e577fe}) across 67~project
modules (\texttt{12{,}340} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S31Transfer.main_result} (\nolinkurl{Nine/S31Main.lean}),
\nolinkurl{Nine.S31Arc.conv} (\nolinkurl{Nine/S31Conv.lean}), the
2{,}614-cell rational allocation certificate
\nolinkurl{Nine.S31Grid.rational_certificate} (\nolinkurl{Nine/S31Grid.lean}),
and the finite witnesses \nolinkurl{Nine.S31TailBridge.divisor848},
\nolinkurl{Nine.S31TailBridge.divisor16564},
\nolinkurl{Nine.S31Polygon.realHexagon},
\nolinkurl{Nine.S31Polygon.integerOctagon}, and
\nolinkurl{Nine.S31Sharp.sharp187} have been independently replayed with
\nolinkurl{LeanChecker.replayFromImports} and depend only on the standard
axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. The rational certificate module
\nolinkurl{Nine/S31Grid.lean} depends solely on Mathlib; the asymptotic
analytic transfer modules transitively import the bundled Lean~4.36.0
Dirichlet GRH progression formalization (\nolinkurl{vendor/grh/src},
credited in \nolinkurl{vendor/README.md}) without adding new axioms.
Kernel checking certifies the formalized proof terms relative to the
stated Lean definitions and bundled libraries, and does not replace
independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. In particular, the discrete switching construction,
the analytic dilated-prime convolution input, and the exact divisor
preservation past $N^{0.507}$ drew on separate platform submissions
documented in the accompanying records. The rational allocation
certificate on $2{,}614$ cells, the two finite test tables ($N=848$ and
$N=16564$), and the standalone verification script in
\texttt{checks/verify.py} provide reproducible checks of the finite
identities and inequalities. OpenAI Codex helped us draft and revise
the manuscript, reorganize the analytic and combinatorial components,
and prepare the verification files. The companion Lean~4.36.0 formalization builds on Mathlib and, for the asymptotic analytic transfer modules, on bundled upstream Dirichlet GRH progression sources credited in \texttt{lean/vendor/README.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape Independent Researcher (all authors)\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Zixi Li &
\href{mailto:beijingshidisanjiaotongwei@gmail.com}{\nolinkurl{beijingshidisanjiaotongwei@gmail.com}} &
\href{https://orcid.org/0009-0008-3217-380X}{\nolinkurl{https://orcid.org/0009-0008-3217-380X}}\\
Yu Peng &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}

\end{document}